\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{remark}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb Z}
\allowdisplaybreaks
\title[Matter in the rooms]{Matter in the rooms:\\ how light stays round while the families mix}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\subjclass[2020]{81T25, 20F55, 52B15, 81V25}
\keywords{24-cell, mirrors, reflection positivity, families, light cone, quark mixing}
\begin{document}
\begin{abstract}
In the previous works of this series the solids protect the light only if the quarks do not mix. Here we move the matter from the points of the crystal to the rooms between them. A room is a regular tetrahedron of four points, one of each kind, with a hole at the top. It has five doors, and every step through a door crosses exactly one mirror, along its normal. With one spinor in each room we prove that the theory has a positive norm in all the $12$ directions of the mirrors, with the forces, the Higgs field and the masses included. The mirrors never change the kind of a point, and therefore $96$ rotations survive when the families become different. They are enough to keep all the laws of matter and forces round, up to terms that are suppressed by two powers of the size of the crystal. The families need no new label, i.e., without forces, and for a mass of the wall between $2$ and $4$, the rooms carry three light waves, with the same three patterns of signs that we had on the points. We write them in closed form, and we prove that there are no others. The masses live on the doors and on the edges of the rooms, and together they allow the measured mixing of the quarks. There is a price. The rooms are $48$ for each point, the three families still have three mirror families on the other wall, the interval of the wall mass is a choice, and no mass is predicted.
\end{abstract}
\maketitle

\section{Introduction and motivations}
In a museum we can look at the paintings from the middle of a room, or we can stay in a corner where four rooms meet. From the corner we see more, but we must cross the walls at strange angles. From the middle we go to the next room through a door, and we always cross the wall straight. In this work we do with the matter the same thing. We leave the corners and we go to live in the rooms.

The reason is a conflict. In \cite{C24} the matter lives on the points of the crystal of the $24$-cell, and there are three families, that are three waves on four kinds of points \cite{C9}. A theory of this type must have a positive norm, i.e., the probabilities must be positive, and in \cite{C26} we proved that positivity asks a price, because only the rotations of a hypercube survive. In \cite{C36} we saw the consequence. If the three families have different masses and the quarks mix, only $32$ rotations remain, and the light can travel with different speeds in different directions. \emph{The solid protects the light, or it allows the mixing, but not both.} There was a second problem. The masses that live on the points give a mixing that is too small, i.e., at most $0.0120$ against the measured $0.0421$ \cite{C32}. Can we find a place for the matter where these problems disappear together?

\begin{table}[ht]\centering\small
\begin{tabular}{lll}\toprule
question & matter on the points & matter in the rooms\\\midrule
how many rotations have a positive theory? & $192$ \cite{C24,C26} & $576$\\
in how many directions is the norm positive? & $4$ & $12$ (Thm.~\ref{thm:pos})\\
rotations when the families are different & $32$ \cite{C36} & $96$ (Prop.~\ref{prop:kind})\\
free laws of the light that are not round & $4$ & none (Thm.~\ref{thm:light})\\
light waves of free matter on a wall & three & three (Thm.~\ref{thm:three})\\
mixing of the quarks & too small, or on the links & possible (Prop.~\ref{prop:mass})\\
masses predicted & none & \textbf{none}\\
mirror families on the other wall & yes & \textbf{yes}\\
spinors for each point and layer & $1$ & $48$\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{Synoptic table.} The first column of answers is for the action of \cite{C24}.}\label{tab:syn}
\end{table}

\emph{What was known.} The idea of a fermion in the chambers between the mirrors is not ours. Cox \cite{Co} puts one spinor of Wilson in each chamber of the affine group of $F_4$, that are $1152$ for each point. He proves the positivity through all the mirrors, with the forces integrated, and he proves that at zero mass there is only one light Dirac wave. In a remark he considers also the $48$ chambers that we use here, with the same five weights, and he notes that they satisfy the same theorem and have one light wave. In his work the forces live on the bonds between the points, and then the spinor of these $48$ chambers has charge four. He studies also the walls in a fifth direction. Kulkarni \cite{Ku} studies positive fermions on the points of the same lattice. The general argument for the positivity is the one of Osterwalder and Seiler \cite{OSe}, the walls are due to Kaplan \cite{Ka} and Shamir \cite{Sha}, and the groups generated by mirrors are in \cite{Hum}. \emph{What we add} is the use of the rooms for the families. We put the forces on the doors, so that the charge is one. We study the interval of the wall mass where, without forces, three waves are light, and we find that they have the momenta and the signs of the three families of \cite{C9}. We show that the mirrors never exchange the kinds, and that this protects the light also when the quarks mix. We did not find these points in the works above, but our search was short.

In Sec.~2 we describe the rooms. In Sec.~3 we write the action and we count its light waves. Sec.~4 is on the mirrors, Sec.~5 on the light, and Sec.~6 on the masses. Sec.~7 contains the accounts and the price.

\section{The rooms}
\subsection{Four points and a hole} The points of the crystal are the vectors of $\ZZ^4$ with even sum. They form the lattice $\Lambda$, also called $D_4$. The \emph{holes} are the points at distance $1$ from the nearest points of $\Lambda$, e.g., $e_1$ and $\frac12(1,1,1,1)$. There are three holes for each point. Let $\Lambda'\subset\Lambda$ be the lattice generated by $2\ZZ^4$ and $(1,1,1,1)$. The quotient $\Lambda/\Lambda'$ has four elements, that we call the \emph{kinds} of the points.

The \emph{directions} are the $24$ unit vectors $\pm e_i$ and $\frac12(\pm1,\pm1,\pm1,\pm1)$, i.e., the vertices of a $24$-cell. As quaternions they are the $24$ motions of the tetrahedron, that form the group $2T$. The \emph{mirrors} are the hyperplanes
\begin{equation}\label{mir} n\cdot x=k,\qquad n\ \text{a direction},\ k\in\ZZ . \end{equation}
There are $12$ families of parallel mirrors. The \emph{rooms} are the regions in which the mirrors divide the space.

\begin{prop}[the rooms]\label{prop:room}
\begin{itemize}
\item[(a)] Each room is a simplex with five vertices, i.e., one hole and four points of $\Lambda$. The four points are the vertices of a regular tetrahedron with edge $\sqrt2$, they are one of each kind, and their vectors from the hole are orthonormal. There are $48$ rooms for each point.
\item[(b)] Let the door opposite to the hole have the weight $w=2$ and the other four the weight $w=1$, and let $n$ be the outgoing unit normals. Then $\sum wn=0$, and the centre $\frac16(2\,\mathrm{hole}+\sum\mathrm{points})$ of the room is at the distance $\frac16$ from all the doors.
\item[(c)] Two rooms with a common door are one the mirror image of the other. The step between their centres is $n/3$. It crosses exactly one mirror, along its normal, and the normals of the doors are the $24$ directions.
\end{itemize}
\end{prop}
\begin{proof}
The vectors $2n$ are a root system of type $D_4$, and the mirrors \eqref{mir} are the ones of its affine group. Hence the rooms are simplices, and the group generated by the mirrors acts on them simply transitively \cite{Hum}. It is enough to look at one of them. The room with the hole $e_1$ and the points $0$, $e_1+e_2$, $e_1+e_3$, $e_1+e_4$ is limited by the mirrors $x_2=0$, $x_3=0$, $x_4=0$, $x_1=1$ and $x_1-x_2-x_3-x_4=0$. To see it we write $x=e_1-ae_1+be_2+ce_3+de_4$, with $a,b,c,d\geq0$ and $a+b+c+d\leq1$, where $a$ is the coordinate of the point $0$. The doors opposite to the four points are $a=0$, $b=0$, $c=0$, $d=0$, with outgoing normals $e_1,-e_2,-e_3,-e_4$. The door opposite to the hole has the outgoing normal $\frac12(-1,1,1,1)$, and twice this vector cancels the sum of the others. No other mirror enters in the simplex, because each $n\cdot x$ takes on its five vertices only values in an interval $[k,k+1]$. The volume is $\frac1{24}$, and the volume for each point is $2$, thus there are $48$ rooms. The centre is $\frac16(5,1,1,1)$, at the distance $\frac16$ from all the doors, and (c) follows from the reflection. The four points of this room are one of each kind, and by Prop.~\ref{prop:kind} the mirrors carry this property to all the rooms.
\end{proof}

Thus four doors have a kind, i.e., the kind of the point in front of them, and the fifth door is the face with the four points. In the fifth door all the kinds are equal. A pair of doors meets in a triangle. Around a triangle there are $4$ rooms if it contains the hole, and $6$ rooms if it does not. This gives, for each point of $\Lambda$, $120$ doors, $72$ loops with four rooms and $32$ loops with six rooms.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line join=round,line cap=round,scale=1.0]
\fill[blue!7] (-1.75,-.75)--(-.35,-1.45)--(1.75,-.6)--(.3,.15)--cycle;\draw[line width=1pt] (-1.75,-0.75)--(-0.35,-1.45);\draw[line width=1pt] (-0.35,-1.45)--(1.75,-0.6);\draw[line width=1pt] (-1.75,-0.75)--(1.75,-0.6);\draw[densely dashed,thin] (-1.75,-0.75)--(0.3,0.15);\draw[densely dashed,thin] (-0.35,-1.45)--(0.3,0.15);\draw[densely dashed,thin] (1.75,-0.6)--(0.3,0.15);\draw[gray!70,line width=.8pt] (0,2.5)--(-1.75,-0.75);\draw[gray!70,line width=.8pt] (0,2.5)--(-0.35,-1.45);\draw[gray!70,line width=.8pt] (0,2.5)--(1.75,-0.6);\draw[gray!70,line width=.8pt,dashed] (0,2.5)--(0.3,0.15);\shade[ball color=red!75!black] (-1.75,-0.75) circle(.13);\shade[ball color=blue!75!black] (-0.35,-1.45) circle(.13);\shade[ball color=green!45!black] (1.75,-0.6) circle(.13);\shade[ball color=orange!90!black] (0.3,0.15) circle(.13);\draw[thick,fill=white] (0,2.5) circle(.12);\node[right=3pt,font=\small] at (0,2.5) {hole};\shade[ball color=gray!30] (0,.0) circle(.17);\node[font=\small] at (0,-2.05) {one room, five doors};
\begin{scope}[xshift=3.6cm,yshift=-1.45cm]\fill[blue!7] (0,0)--(1,0)--(0.5,0.866)--cycle;\fill[blue!7] (1,0)--(2,0)--(1.5,0.866)--cycle;\fill[blue!7] (2,0)--(3,0)--(2.5,0.866)--cycle;\fill[blue!7] (3,0)--(4,0)--(3.5,0.866)--cycle;\fill[blue!7] (0.5,0.866)--(1.5,0.866)--(1,1.732)--cycle;\fill[blue!7] (1.5,0.866)--(2.5,0.866)--(2,1.732)--cycle;\fill[blue!7] (2.5,0.866)--(3.5,0.866)--(3,1.732)--cycle;\fill[blue!7] (3.5,0.866)--(4.5,0.866)--(4,1.732)--cycle;\fill[blue!7] (0,1.732)--(1,1.732)--(0.5,2.598)--cycle;\fill[blue!7] (1,1.732)--(2,1.732)--(1.5,2.598)--cycle;\fill[blue!7] (2,1.732)--(3,1.732)--(2.5,2.598)--cycle;\fill[blue!7] (3,1.732)--(4,1.732)--(3.5,2.598)--cycle;\draw[gray!75,line width=.7pt] (0.000,0.000)--(1.000,0.000);\draw[gray!75,line width=.7pt] (0.000,0.000)--(0.500,0.866);\draw[gray!75,line width=.7pt] (1.000,0.000)--(2.000,0.000);\draw[gray!75,line width=.7pt] (1.000,0.000)--(0.500,0.866);\draw[gray!75,line width=.7pt] (1.000,0.000)--(1.500,0.866);\draw[gray!75,line width=.7pt] (2.000,0.000)--(3.000,0.000);\draw[gray!75,line width=.7pt] (2.000,0.000)--(1.500,0.866);\draw[gray!75,line width=.7pt] (2.000,0.000)--(2.500,0.866);\draw[gray!75,line width=.7pt] (3.000,0.000)--(4.000,0.000);\draw[gray!75,line width=.7pt] (3.000,0.000)--(2.500,0.866);\draw[gray!75,line width=.7pt] (3.000,0.000)--(3.500,0.866);\draw[gray!75,line width=.7pt] (4.000,0.000)--(3.500,0.866);\draw[gray!75,line width=.7pt] (4.000,0.000)--(4.500,0.866);\draw[gray!75,line width=.7pt] (0.500,0.866)--(1.500,0.866);\draw[gray!75,line width=.7pt] (0.500,0.866)--(0.000,1.732);\draw[gray!75,line width=.7pt] (0.500,0.866)--(1.000,1.732);\draw[gray!75,line width=.7pt] (1.500,0.866)--(2.500,0.866);\draw[gray!75,line width=.7pt] (1.500,0.866)--(1.000,1.732);\draw[gray!75,line width=.7pt] (1.500,0.866)--(2.000,1.732);\draw[gray!75,line width=.7pt] (2.500,0.866)--(3.500,0.866);\draw[gray!75,line width=.7pt] (2.500,0.866)--(2.000,1.732);\draw[gray!75,line width=.7pt] (2.500,0.866)--(3.000,1.732);\draw[gray!75,line width=.7pt] (3.500,0.866)--(4.500,0.866);\draw[gray!75,line width=.7pt] (3.500,0.866)--(3.000,1.732);\draw[gray!75,line width=.7pt] (3.500,0.866)--(4.000,1.732);\draw[gray!75,line width=.7pt] (4.500,0.866)--(4.000,1.732);\draw[gray!75,line width=.7pt] (0.000,1.732)--(1.000,1.732);\draw[gray!75,line width=.7pt] (0.000,1.732)--(0.500,2.598);\draw[gray!75,line width=.7pt] (1.000,1.732)--(2.000,1.732);\draw[gray!75,line width=.7pt] (1.000,1.732)--(0.500,2.598);\draw[gray!75,line width=.7pt] (1.000,1.732)--(1.500,2.598);\draw[gray!75,line width=.7pt] (2.000,1.732)--(3.000,1.732);\draw[gray!75,line width=.7pt] (2.000,1.732)--(1.500,2.598);\draw[gray!75,line width=.7pt] (2.000,1.732)--(2.500,2.598);\draw[gray!75,line width=.7pt] (3.000,1.732)--(4.000,1.732);\draw[gray!75,line width=.7pt] (3.000,1.732)--(2.500,2.598);\draw[gray!75,line width=.7pt] (3.000,1.732)--(3.500,2.598);\draw[gray!75,line width=.7pt] (4.000,1.732)--(3.500,2.598);\draw[gray!75,line width=.7pt] (4.000,1.732)--(4.500,2.598);\draw[gray!75,line width=.7pt] (0.500,2.598)--(1.500,2.598);\draw[gray!75,line width=.7pt] (1.500,2.598)--(2.500,2.598);\draw[gray!75,line width=.7pt] (2.500,2.598)--(3.500,2.598);\draw[gray!75,line width=.7pt] (3.500,2.598)--(4.500,2.598);\shade[ball color=red!75!black] (0.000,0.000) circle(.09);\shade[ball color=blue!75!black] (1.000,0.000) circle(.09);\shade[ball color=green!45!black] (2.000,0.000) circle(.09);\shade[ball color=red!75!black] (3.000,0.000) circle(.09);\shade[ball color=blue!75!black] (4.000,0.000) circle(.09);\shade[ball color=green!45!black] (0.500,0.866) circle(.09);\shade[ball color=red!75!black] (1.500,0.866) circle(.09);\shade[ball color=blue!75!black] (2.500,0.866) circle(.09);\shade[ball color=green!45!black] (3.500,0.866) circle(.09);\shade[ball color=red!75!black] (4.500,0.866) circle(.09);\shade[ball color=red!75!black] (0.000,1.732) circle(.09);\shade[ball color=blue!75!black] (1.000,1.732) circle(.09);\shade[ball color=green!45!black] (2.000,1.732) circle(.09);\shade[ball color=red!75!black] (3.000,1.732) circle(.09);\shade[ball color=blue!75!black] (4.000,1.732) circle(.09);\shade[ball color=green!45!black] (0.500,2.598) circle(.09);\shade[ball color=red!75!black] (1.500,2.598) circle(.09);\shade[ball color=blue!75!black] (2.500,2.598) circle(.09);\shade[ball color=green!45!black] (3.500,2.598) circle(.09);\shade[ball color=red!75!black] (4.500,2.598) circle(.09);\draw[->,>=stealth,line width=1.3pt,violet!80!black] (0.500,0.289)--(1.000,0.577);\draw[->,>=stealth,line width=1.3pt,violet!80!black] (1.000,0.577)--(1.500,0.289);\draw[->,>=stealth,line width=1.3pt,violet!80!black] (1.500,0.289)--(2.000,0.577);\draw[->,>=stealth,line width=1.3pt,violet!80!black] (2.000,0.577)--(2.000,1.155);\draw[->,>=stealth,line width=1.3pt,violet!80!black] (2.000,1.155)--(2.500,1.443);\shade[ball color=gray!30] (0.500,0.289) circle(.085);\shade[ball color=gray!30] (1.000,0.577) circle(.085);\shade[ball color=gray!30] (1.500,0.289) circle(.085);\shade[ball color=gray!30] (2.000,0.577) circle(.085);\shade[ball color=gray!30] (2.000,1.155) circle(.085);\shade[ball color=gray!30] (2.500,1.443) circle(.085);\node[font=\small] at (2.2,-.6) {every step crosses one mirror};\end{scope}
\end{tikzpicture}
\caption{\emph{Left: a room. The four coloured points are one of each kind, and they form a regular tetrahedron. The hole at the top is in the fourth direction, at the same distance from the four points, and the matter (the grey ball) lives in the middle. Right: the same construction in the plane, where the kinds are three. Two rooms with a common door are mirror images, thus every step from centre to centre crosses only one mirror, and it crosses it straight.}}\label{fig:room}
\end{figure}

\subsection{The mirrors do not change the kind} This is the simple fact on which the work rests.

\begin{prop}\label{prop:kind}
Let $\mathsf W$ be the group generated by all the mirrors \eqref{mir}. Every element of $\mathsf W$ sends each point of $\Lambda$ to a point of the same kind. The translations of $\mathsf W$ are the lattice $\Lambda'$. The orthogonal parts form a group of order $192$, that contains $96$ rotations. They are $x\mapsto lxr^{-1}$ with quaternions $l,r\in2T$, and both $l$ and $r$ take all the values in $2T$. The elements with $r=1$ are the ones with $l\in Q_8=\{\pm1,\pm i,\pm j,\pm k\}$.
\end{prop}
\begin{proof}
The reflection in \eqref{mir} is $x\mapsto x-2(n\cdot x-k)n$. For $x\in\Lambda$ the number $n\cdot x$ is an integer, because the sum of the coordinates is even. Hence $x$ moves by an integer multiple of $2n$, and the vectors $2n$ generate exactly $\Lambda'$. The product of the reflections with the same $n$ and with $k=1$ and $k=0$ is the translation by $2n$. The orthogonal parts are the group of Weyl of $D_4$, that has $192$ elements. The reflection with $k=0$ is $x\mapsto-n\bar xn$, and the product of two of them is $x\mapsto(m\bar n)\,x\,(\bar nm)$. For $n=1$ we have $l=m$, that is any element of $2T$, and in the same way for $r$. The number of the pairs $(l,r)$ is $2\cdot96=192$, and $r$ takes $24$ values, thus there are $8$ pairs with $r=1$. They form a normal subgroup of $2T$ with $8$ elements, i.e., $Q_8$.
\end{proof}

All the motions of the crystal send mirrors to mirrors and rooms to rooms, also the ones that exchange the kinds. They contain the $576$ rotations of the $24$-cell, and modulo $\mathsf W$ they give the group $S_4$ of the permutations of the four kinds.

\section{One spinor in each room}
\subsection{The action} We put one Dirac spinor $\psi$ in each room and one element of the gauge group on each door, i.e., one $U_{xy}$ for each pair of neighbouring rooms, with $U_{yx}=U_{xy}^{-1}$. We write $\gamma\cdot n=\sum_\mu n_\mu\gamma_\mu$ with hermitian matrices. The operator is
\begin{equation}\label{D} (D\psi)_x=6\,\psi_x-\sum_{\text{doors of }x}w\,(1+\gamma\cdot n)\,U_{xy}\,\psi_y , \end{equation}
where $y$ is the room behind the door and $n$ the outgoing normal. It is the law of \cite{C34}, where a particle is turned by the step that it makes and all the steps are added. There is no free number in \eqref{D}. Here $6=\sum w$, and the weights are fixed by $\sum wn=0$ up to the unit. Without forces, and up to the normalisation and the sign of $\gamma$, it is the operator of the $48$ chambers of \cite{Co}.

\begin{prop}\label{prop:one}
We have $D=R+A$, where $R$ is hermitian and commutes with $\gamma_5$, $A$ is antihermitian and anticommutes with $\gamma_5$, and
\begin{equation}\label{R} \langle\psi,R\psi\rangle=\sum_{\text{doors}}w\,|\psi_x-U_{xy}\psi_y|^2\geq0 . \end{equation}
Without forces the equation $D\psi=0$ has, among the waves, only the four constant ones, and near to them $D=-\frac i2\,\gamma\cdot p$ at the first order, with the same slope in all the directions.
\end{prop}
\begin{proof}
On a door the two steps have the matrices $w(1+\gamma\cdot n)$ and $w(1-\gamma\cdot n)$. The part with $1$ is hermitian, and the part with $\gamma\cdot n$ is antihermitian. The sum of the weights of a room is $6$, and \eqref{R} follows. If $D\psi=0$ then $\langle\psi,R\psi\rangle=0$, and $\psi$ is equal in all the rooms, because we can go from a room to every other one through the doors. Conversely, on a constant spinor $D\psi=6\psi-\sum w(1+\gamma\cdot n)\psi=0$, for $\sum wn=0$. The first order is the mean on the rooms of $-\sum w(1+\gamma\cdot n)\,i\,p\cdot n/3$. The term without $\gamma$ is zero. The mean of $\sum w\,n_\mu n_\nu$ is a multiple of $\delta_{\mu\nu}$, by the symmetry, and its trace is $6$, hence we obtain $-\frac i3\cdot\frac64\,\gamma\cdot p$.
\end{proof}

\subsection{The wall chooses how many} As in \cite{C24} we use the walls of \cite{Ka,Sha} to obtain waves with one handedness. There is a fifth direction with layers $n=1,\dots,N$, and the action in the first half of it is
\begin{equation}\label{five} (D+1-m)\psi_n-P_+\psi_{n+1}-P_-\psi_{n-1},\qquad P_\pm=\tfrac12(1\pm\gamma_5),\quad\psi_0=0 . \end{equation}
The number $m$ is the \emph{mass of the wall}. The operator $D$ has a simple square, and this decides everything.

\begin{prop}[the square]\label{prop:square}
Without forces $D^\dagger D=R^2+G$ with $G=RA-AR-A^2\geq0$. Hence for each real $a$ we have $\|(D-a)\psi\|^2=\|(R-a)\psi\|^2+\langle\psi,G\psi\rangle$, and if $D\psi=a\psi$ then $R\psi=a\psi$ and $A\psi=0$.
\end{prop}
\begin{proof}
Let $T_0$ be the step through the fifth door, with $w=2$, and $T_i$ the one through the door opposite to the point of the kind $i$. Let $n_0,n_i$ be the outgoing normals, that depend on the room. Behind the door $j$ the normal $n_i$ becomes $n_i-2(n_i\cdot n_j)n_j$. We have $R=6-\sum wT$ and $A=-\sum w\,\gamma\cdot n\,T$. In $G$ the mixed terms of two doors $i,j\neq0$ cancel, because their normals are orthogonal. The terms with the same door twice give $8-2\sum w^2\gamma\cdot n=8-4\gamma\cdot n_0$, for $\sum wn=0$. For the doors $0$ and $i$ we have $n_0\cdot n_i=-\frac12$, thus $\nu_i=n_0+n_i$ is a unit vector and $\gamma\cdot\nu_i\,\gamma\cdot n_i=1+\gamma\cdot n_0\,\gamma\cdot n_i$. Their terms are $2(1-\gamma\cdot\nu_i)(C_i+C_i^{-1})$, where
\begin{equation}\label{C} C_i=-\gamma\cdot\nu_i\;\gamma\cdot n_i\;T_0T_i,\qquad C_i^{-1}=-\gamma\cdot\nu_i\;\gamma\cdot n_0\;T_iT_0 . \end{equation}
Since $\sum_i2(1-\gamma\cdot\nu_i)=8-4\gamma\cdot n_0$, we obtain
\begin{equation}\label{G} G=2\sum_{i=1}^4(1-\gamma\cdot\nu_i)(1+C_i+C_i^{-1}) . \end{equation}
The unitary operator $C_i$ moves by two rooms in a loop of six, and it turns the spin by $120^\circ$. The change of the normals gives $C_i^3=1$ and $C_i\,\gamma\cdot\nu_i=\gamma\cdot\nu_i\,C_i$. Hence $1+C_i+C_i^{-1}$ has the values $0$ and $3$, and $G$ is a sum of products of two positive operators that commute. The rest follows from $(D-a)^\dagger(D-a)=D^\dagger D-2aR+a^2$ and from $A=D-R$.
\end{proof}

\begin{thm}[waves on a wall]\label{thm:wall}
Without forces, and for $N\to\infty$, the light waves on the wall $n=1$ with momentum $p$ have $\gamma_5=1$ in all the layers. They correspond to the vectors $v$ with $\gamma_5v=v$ and
\begin{equation}\label{win} R(p)\,v=\lambda v,\qquad A(p)\,v=0,\qquad m-2<\lambda<m . \end{equation}
\end{thm}
\begin{proof}
We look for the solutions of \eqref{five} that decrease with $n$. Let $u_n,v_n$ be the parts of $\psi_n$ with $\gamma_5=1$ and $\gamma_5=-1$, and $B=R+1-m$. The equations are
\begin{equation}\label{mix} u_{n+1}=Bu_n+Av_n,\qquad v_{n-1}=Bv_n+Au_n,\qquad v_0=0 . \end{equation}
We bring all the terms to one side, and we take the sum of the squares over $n\geq1$. By Prop.~\ref{prop:square} $\|(B+A)\psi_n\|^2=\|B\psi_n\|^2+\langle\psi_n,G\psi_n\rangle$. In the mixed products $A$ appears only in the real part of $\sum_n(\langle Av_n,u_{n+1}\rangle+\langle Au_{n+1},v_n\rangle)$, that is zero because $A$ is antihermitian. Therefore
\begin{equation}\label{sumsq} 0=\sum_{n\geq1}\Bigl(\langle\psi_n,G\psi_n\rangle+\|u_{n+1}-Bu_n\|^2+\|v_{n-1}-Bv_n\|^2\Bigr) . \end{equation}
Every term is zero, and \eqref{mix} gives $Av_n=Au_n=0$. \emph{The two signs of $\gamma_5$ separate}. For the first sign the equations are $u_{n+1}=(R+1-m)u_n$ and $Au_n=0$. Thus $u_1$ is in the largest subspace that is killed by $A$ and preserved by $R$, and there $R$ can be diagonalised. The component with the value $\lambda$ is multiplied by $\lambda+1-m$ at each layer, and it decreases if and only if $|\lambda+1-m|<1$. For the second sign we have $Bv_1=0$ and $Bv_{n+1}=v_n$. Then $B^2v_2=0$, and $B$ is hermitian, hence $v_1=Bv_2=0$. In the same way all the $v_n$ are zero.
\end{proof}

The constant wave has $\lambda=0$, and it is light for $0<m<2$. After this interval it leaves the wall. Who takes its place? The waves of the families in \cite{C9} have the momenta
\begin{equation}\label{K} K_1=\pi(e_2+e_3),\qquad K_2=\pi(e_1+e_3),\qquad K_3=\pi(e_1+e_2). \end{equation}
They take the values $\pm1$ on the four kinds, i.e., they are the characters $\chi_j(P)=e^{iK_j\cdot P}$, and $\sum\chi_j(P)=0$ on the four points of a room.

\begin{thm}[why three]\label{thm:three}
\begin{itemize}
\item[(a)] In \eqref{win} the number $\lambda$ can be only $0,2,4,6,8,10,12$.
\item[(b)] The waves with $\lambda=2$ are exactly three Dirac waves, with the momenta $K_1,K_2,K_3$, i.e.,
\begin{equation}\label{three} \psi_x=\sum_{P\in x}\chi_j(P)\,\gamma\cdot P\;\eta , \end{equation}
where $P$ runs over the four points of the room $x$ and $\eta$ is a constant spinor. Hence for $2<m<4$ there are three light waves on the wall, and no other one.
\end{itemize}
\end{thm}
\begin{proof}
(a) Around a hole $c$ there are $16$ rooms, with the points $c+\varepsilon_jf_j$, where $f_1,\dots,f_4$ are orthonormal and $\varepsilon_j=\pm1$. Let $T_j$ be the step through the door opposite to the point $j$, that changes the sign of $\varepsilon_j$, and $T_0$ the one through the fifth door. The normals are $-\varepsilon_jf_j$ and $\frac12\sum\varepsilon_jf_j$. With $g_j=\varepsilon_j\,\gamma\cdot f_j$ and $s=\frac12\sum g_j$, where $s^2=1$, the equation $A\psi=0$ gives $T_0\psi=\frac12s\sum_jg_jT_j\psi$. \emph{The fifth door is decided by the other four}, and
\begin{equation}\label{N} (6-R)\psi=\sum_jT_j\psi+2T_0\psi=N\psi,\qquad N=\sum_jT_j+s\sum_jg_jT_j , \end{equation}
that is an operator on the $16$ rooms only. We write $\psi$ on them as a sum of products of different $g_j$, that act on constant spinors. If $z$ is a product of $k$ of them, then $T_jz=(-1)^kg_jzg_j$, and the formula for $T_0$ becomes $T_0z=(-1)^kszs$. These are the reflections in the directions $f_j$ and $\frac12\sum f_j$, acting on the forms of degree $k$. The first four have the sum $4-2k$, and the last one has the values $\pm1$. Therefore $\lambda=6-N=2k+2\mp2$, with $\binom3k$ and $\binom3{k-1}$ forms, and the values are the ones of the statement.

(b) For $\lambda=2$ we have $k=1$ and $T_0\psi=\psi$, i.e., around each hole $\psi=\sum_jg_ja_j$ with spinors $a_j(c)$ and $\sum_ja_j=0$. If a step exchanges the point $P$ with $P'$, then $\psi$ changes by $\gamma\cdot(P-P')\,a_j$. The vectors $P-P'$ are the shortest ones of $\Lambda'$. The change depends only on $P$ and $P'$, because $c$ is their middle point, and through the fifth door nothing changes. The loops of six rooms say that the sum of these changes on each triangle of points of the same kind is zero. All the triangles of shortest vectors appear, $32$ for each point of a kind, and they generate all the loops. Thus $\psi_x=\sum_{P\in x}G(P)$, where $G$ has these differences. Suppose first that $e^{ip\cdot t}\neq1$ for some $t\in\Lambda'$. Then we can take $G(P)=e^{ip\cdot P}g$, and $\sum_ja_j=0$ becomes $\gamma\cdot\tau\,g=0$ with $\tau=\sum_j\sin(p\cdot f_j)f_j$. If $g\neq0$ then $\tau=0$ for all the three frames, thus $p\cdot2f\in2\pi\ZZ$ for the $24$ directions $f$, that generate $\Lambda'$ when they are doubled. This is a contradiction. The other momenta are $0$ and the $K_j$. For them $G(P+t)-G(P)=\chi(P)L(t)$ for $t\in\Lambda'$, with $L$ linear. If $\chi=1$, the sum of $\psi$ on two opposite rooms around $c$ is zero, hence $4L(c)$ is the same for all the holes, and $L=0$, $\psi=0$. For $K_3$ the condition $\sum_j\chi(c+f_j)\,\gamma\cdot f_j\,L(f_j)=0$ on the three frames gives, with $L_i=L(e_i)$,
\[ \gamma_1L_1+\gamma_2L_2=\gamma_3L_3+\gamma_4L_4,\qquad\gamma_1L_2+\gamma_2L_1=0,\qquad\gamma_3L_4+\gamma_4L_3=0 . \]
Then $L_i=\gamma_i\eta$, and $G(P)=\chi(P)\,\gamma\cdot P\,\eta$ up to a constant for each kind. The sum of these constants is zero, because $\psi$ changes sign between two opposite rooms around $c$, and we obtain \eqref{three}. The same holds for $K_1$ and $K_2$. Conversely \eqref{three} satisfies all the conditions.
\end{proof}

In words, \emph{the four kinds have four characters. The constant one is the wave with $\lambda=0$, and the other three are the families}. The forms of the proof suggest the complete list. At the momenta $0,K_1,K_2,K_3$ we calculated the number of Dirac waves for each $\lambda$, i.e.,
\begin{equation}\label{seq} \begin{array}{c|ccccccc} \lambda&0&2&4&6&8&10&12\\\hline \text{waves}&1&3&3&2&3&3&1 \end{array} \end{equation}
that are $16$, with the multiplicities of $N$ on the $16$ forms. In a search on the other momenta we found nothing else. Each interval $\lambda<m<\lambda+2$ has its own number, and three is the one after the constant wave.

\begin{prop}[three equal cones]\label{prop:cone}
Near each $K_j$, with $p=K_j+q$, the operator $D$ on the waves \eqref{three} is $2+\frac i2\,\gamma\cdot q$ at the first order, where the matrix acts on $\eta$. Hence the three cones are round with the slope $\frac12$ of the constant wave, and the three waves have on the wall the same handedness, that is opposite to the one of the constant wave.
\end{prop}
\begin{proof}
In a room let $s_1,\dots,s_4$ be the vectors from the hole to the points, ordered by the kind, $\hat s=\gamma\cdot s$, $\sigma=\frac12\sum_is_i$ and
\begin{equation}\label{wave} u_j=\tfrac12\sum_i\chi_j(i)\,s_i ,\qquad\psi_j=\hat u_j\,\eta . \end{equation}
This is \eqref{three} divided by two, because $\sum\chi_j=0$. In each room $\sigma,u_1,u_2,u_3$ are orthonormal. The vector $u_j$ is the same behind the fifth door, and behind the door $i$ it is $u_j-\chi_j(i)s_i$. The first order of $D$ between two such waves is the mean on the rooms of $-\frac i3\sum w\,(q\cdot n)\,\hat u_j(1+\gamma\cdot n)\hat u'_j$, where $u'_j$ is the vector behind the door. The term with $1$ has zero mean, because $-1$ is in $\mathsf W$. In the other one the fifth door gives $2(q\cdot\sigma)\hat u_j\hat\sigma\hat u_j=-2(q\cdot\sigma)\hat\sigma$, and the door $i$ gives $(q\cdot s_i)\hat u_j\hat s_i(\hat u_j-\chi_j(i)\hat s_i)=-(q\cdot s_i)\hat s_i$. The sum is $-\gamma\cdot q-2(q\cdot\sigma)\hat\sigma$, with mean $-\frac32\gamma\cdot q$, and we obtain $\frac i2\gamma\cdot q$. For the constant wave the result was $-\frac i2\gamma\cdot p$ on $\psi$. A sign does not change the handedness, but $\hat u_j$ exchanges the two signs of $\gamma_5$. On the wall $\gamma_5\psi=\psi$, thus $\gamma_5\eta=-\eta$ for the three waves.
\end{proof}

\emph{The three families are the three axes of the room that remain when we take away the direction $\sigma$ of the hole.} Theorem \ref{thm:three} says also when the fifth direction without walls has a gap. At its momentum $\theta$ the operator is $B+A-e^{i\theta\gamma_5}$, and as in \eqref{sumsq} the square of its norm on $\psi$ is $\|(B-\cos\theta)\psi\|^2+\sin^2\theta\,\|\psi\|^2+\langle\psi,G\psi\rangle$. It vanishes only if $R\psi=\lambda\psi$ and $A\psi=0$ with $\lambda=m$ or $\lambda=m-2$. \emph{Hence there is a gap for every $m$ that is not one of the numbers $0,2,\dots,14$}, and it has a positive minimum on all the momenta, because they form a compact set. For $m=3$ we calculated that the minimum is $1$.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round,scale=1.0]
\fill[gray!12] (-1.6,0) rectangle (0,1.5);\fill[blue!12] (0,0) rectangle (3,1.5);\fill[violet!17] (3,0) rectangle (6,1.5);\fill[gray!12] (6,0) rectangle (8.2,1.5);\draw[->,>=stealth,thick] (-1.6,0)--(8.6,0) node[right] {$m$};\draw[thick] (0,.12)--(0,-.12) node[below] {$0$};\draw[thick] (3,.12)--(3,-.12) node[below] {$2$};\draw[thick] (6,.12)--(6,-.12) node[below] {$4$};\node[font=\small] at (-.8,.75) {none};\node[font=\small,align=center] at (1.5,.55) {one wave};\shade[ball color=gray!30] (1.5,1.08) circle(.13);\shade[ball color=red!75!black] (4.1,1.08) circle(.13);\shade[ball color=blue!75!black] (4.5,1.08) circle(.13);\shade[ball color=green!45!black] (4.9,1.08) circle(.13);\node[font=\small] at (4.5,.55) {three waves};\node[font=\small] at (7.1,.75) {three others};
\end{tikzpicture}
\caption{\emph{The light waves on one wall as a function of the mass $m$ of the wall. For $0<m<2$ there is one, the constant wave. For $2<m<4$ it is replaced by three waves, that take the values $\pm1$ on the four kinds of points. They are the families. For $4<m<6$ there are three different ones, by \eqref{seq}.}}\label{fig:wall}
\end{figure}

Therefore, \emph{without forces and for $2<m<4$ one spinor in each room gives three families on this wall}. Nothing else is light on it. They have no label of family. They are the same three waves that we had on the points, i.e., the three ways to divide four kinds in two pairs, and the motions of the crystal exchange them as the group $S_4$ exchanges the three pairs of opposite edges of a tetrahedron. In the middle of the interval, for $m=3$, the factor $\lambda+1-m$ is zero, and the three waves live only in the first layer.

\section{The mirrors give a positive norm}
\subsection{The fields} We write the complete action. The matter is made of the doublets $\psi_D=(Q,L)$ and the singlets $\psi_S=(u,d,e,\nu)$ as in \cite{C24}. They have the action \eqref{five}, where for the singlets $P_+$ and $P_-$ are exchanged. For the forces we divide each step in two halves, $U_{xy}=U_{xd}U_{dy}$, where $d$ is the door, and we have one element of the group for each half. We have also the gauge transformations on the doors, hence only the product $U_{xy}$ is new. The action of the forces is $-\beta\sum\mathrm{Re\,Tr}\,U(\text{loop})$, summed over the loops around the triangles, with a coefficient for the loops of four rooms and one for the loops of six rooms, for each factor of the group. The Higgs field $H_d$ lives \emph{on the doors}. The field $\phi$ that distinguishes the kinds lives on the points, as in \cite{C24}, and it is real. The masses are in the first layer, i.e.,
\begin{equation}\label{Y} S_Y=-\sum_{x,d}\,g_d\,\bar Q_x\,U_{xd}H_dU_{dy}\,(1+\gamma\cdot n)\,u_y+\sum_x\sum_{i<j}g_{ij}\,\bar Q_x\,\hat s_i\hat s_j\,\bar H_x\,u_x+\dots, \end{equation}
where the dots are the conjugate terms, i.e., $-g_d^*\,\bar u_x(\dots)^\dagger(1+\gamma\cdot n)Q_y$ and $g_{ij}^*\,\bar u_x\hat s_j\hat s_i\bar H_x^\dagger Q_x$, and similar terms for the other singlets. Here $\bar H_x$ is the mean of $U_{xd}H_d$ on the five doors of the room, $s_1,\dots,s_4$ are the four orthonormal vectors from the hole to the points, ordered by the kind, and $\hat s=\gamma\cdot s$. The complex coefficient $g_d$ can depend on the values of $\phi$ on the points of the door $d$, and $g_{ij}$ on the values on the points of the edge $ij$. The bosons have any real interaction inside a room, e.g., $|U_{xd}H_d-U_{xd'}H_{d'}|^2$ and functions of $\phi$ and $|H|^2$. We take $|H|$ bounded, as in \cite{C24}.

\subsection{The theorem} Let $\theta$ be the reflection in one of the mirrors \eqref{mir}, with normal $\nu$ that goes to the future. On the fermions it is antilinear, it reverses the products, and
\begin{equation}\label{th} \theta\psi_x=\bar\psi_{\theta x}\,\gamma\cdot\nu,\qquad\theta\bar\psi_x=\gamma\cdot\nu\,\psi_{\theta x} . \end{equation}
The bosons go to their complex conjugates at the reflected places. We work in a finite union of rooms that is symmetric under $\theta$, with open ends. The future is the algebra $\mathcal A_+$ generated by the fields in the rooms after the mirror, by the half steps that start there, and by the bosons that live on the mirror.

\begin{thm}[positivity in twelve directions]\label{thm:pos}
Let the coefficients of the loops be $\beta\geq0$, and let $\sup|g_d|\,\sup|H|\leq1$, where for more types of matter $|g_d|$ is the norm of the matrix of the coefficients. Then $\langle\theta(F)F\rangle\geq0$ for every $F\in\mathcal A_+$, for every one of the mirrors \eqref{mir}, for every real $m$, every $N$ and every value of the $g_{ij}$.
\end{thm}
\begin{proof}
\emph{No fermion is on a mirror}, and a mirror does not cut any room. Hence each term of the action that lives in one closed room belongs to one side. These are the terms with $6+1-m$, the steps in the fifth direction, the $g_{ij}$ and the interactions of the bosons. The last ones can contain bosons on the mirror, and if they live entirely on the mirror we divide them in two halves. The map $\theta$ sends the terms of a room to the ones of the reflected room. For $\bar\psi P_+\psi'$ we have $\theta(\bar\psi_xP_+\psi'_x)=\bar\psi'_{\theta x}P_-\psi_{\theta x}$, that is the opposite step in the fifth direction. For $\hat s_i\hat s_j$ we use that $\gamma\cdot\nu\,\hat s\,\gamma\cdot\nu=-\hat s'$, where $s'$ is the reflected vector, that goes to the point of the same kind by Prop.~\ref{prop:kind}. Hence the term with $g_{ij}$ goes to its conjugate in the reflected room.

\emph{The steps through the mirror.} Let $y$ be a room of the future with a door $d$ on the mirror. Then the other room of the door is $\theta y$, and the step is along $\nu$. Let $\chi=U_{dy}\psi_y$ and $\bar\chi=\bar\psi_yU_{yd}$, that are in $\mathcal A_+$. By \eqref{th} the spinors of the room $\theta y$, carried to the door, are $\theta(\chi)\gamma\cdot\nu$ and $\gamma\cdot\nu\,\theta(\bar\chi)$. The steps contribute to $-S$ with
\begin{equation}\label{cross} \theta(\chi)\,\gamma\cdot\nu(1+\gamma\cdot\nu)\,C\,\chi+\bar\chi\,(1-\gamma\cdot\nu)\gamma\cdot\nu\,C\,\theta(\bar\chi) , \end{equation}
where $C$ acts on the types of matter. It is $w$ on the diagonal, and it contains $g_dH_d$ between $Q$ and $u$ and its conjugate between $u$ and $Q$. We have $\gamma\cdot\nu(1+\gamma\cdot\nu)=1+\gamma\cdot\nu\geq0$. In the second term $(1-\gamma\cdot\nu)\gamma\cdot\nu=-(1-\gamma\cdot\nu)$, and the exchange of the two anticommuting factors gives another sign. Both the matrices are therefore positive, if $C\geq0$, and this is true since $w\geq1$ and the norm of the rest is at most $1$. The matrix $C$ depends only on the bosons on the mirror. When they are fixed, \eqref{cross} is a sum of terms $\theta(B)B$ with $B\in\mathcal A_+$.

\emph{The loops.} Two neighbouring rooms are separated by one mirror only, and it contains their door. Hence a loop around a triangle meets only the mirrors that contain the triangle, and each of them cuts the loop in two doors, that divide it in two reflected roads. If $V$ is the product along the road in the future, from a door of the mirror to the other, the term is $\beta\,\mathrm{Re\,Tr}(V\,\theta(V)^{T})$, i.e., $\frac\beta2\sum_{ab}\bigl(V_{ab}\theta(V_{ab})+\text{c.c.}\bigr)$, that has the same form for $\beta\geq0$.

\emph{Conclusion.} We have $-S=\mathcal A+\theta(\mathcal A)+\sum\theta(B)B$, where $\mathcal A$ is in the future. The products and the sums of the terms $\theta(G)G$ with positive coefficients, for $G$ of definite parity, have again this form. We expand the exponential of the last sum, and for fixed bosons on the mirror the integral of each term is the product of an integral on the future and of its complex conjugate. The integral on the bosons of the mirror has a positive weight. This is the argument of \cite{OSe}.
\end{proof}

In \cite{C24} the theorem was true for a single direction and its images under the hypercube, and a mass of the points had to respect a bound with the mass of the wall, because the matter was on the mirror. Here this bound is not necessary, since nobody lives on the mirror. We can also take as time \emph{any of the $24$ directions}. This does not contradict the theorem of \cite{C26}, that a positive crystal is a hypercube. There the symmetry acts only on the spin of a point. Here it moves also the rooms, and this is the way out that we left open in that work, with reference to \cite{Co}. We checked the theorem also with a calculation, i.e., in a loop of four and of six rooms with the forces in $\ZZ_3$, summed exactly, where the matrix of the norms of all the bilinears of the future is positive. If the step is not orthogonal to the mirror the same calculation gives a negative norm. The importance of the straight crossing was shown in \cite{Co}.

\section{Light stays round while the families mix}
We suppose that the field $\phi$ takes four different constant values on the four kinds. Then the families have different masses. By Prop.~\ref{prop:kind}, the action with these values has still the whole symmetry $\mathsf W$. Its elements with determinant $-1$ change the sign of $\gamma_5$, and with different walls we can use only the $96$ rotations.

\begin{thm}[everything is round]\label{thm:light}
Let the action be the one of Sec.~4, with $\phi$ equal to any function of the kind. In the quadratic terms of dimension at most four for the gauge fields, the scalars and the Weyl fermions, that are generated at low energy, all the space-time tensors allowed by the $96$ rotations are round. For the light they are only $F^2$ and $F\tilde F$. For the families the kinetic term is $\sum_{ab}Z_{ab}\,\bar\psi_a\,\sigma\cdot\partial\,\psi_b$ with a hermitian matrix $Z$, thus if $Z>0$ all the families have the same maximal speed, that is also the one of the light.
\end{thm}
\begin{proof}
The effective action is invariant under $\mathsf W$, that preserves the values of $\phi$ and does not exchange the waves $K_j$, since their signs under the translations are functions of the kind. Each of these waves has a round cone, and an element of $\mathsf W$ with orthogonal part $g$ sends the wave $\hat u_j\eta$ of \eqref{wave} to $\hat u_j\eta'$, where $\eta'$ is $\eta$ turned by $g$. Thus the group acts on each wave as on an ordinary spinor, in the same way for the three. Let $(a,b)$ be the representation with spin $a$ under $l$ and $b$ under $r$. The product of two vectors is $(0,0)+(1,1)+(1,0)+(0,1)$. By Prop.~\ref{prop:kind} the group contains $Q_8$ acting only on the left, and in the same way only on the right. $Q_8$ acts on the spin $1$ with the three half turns, that have no common fixed vector. Hence only $(0,0)$ is invariant. This is the kinetic term of the scalars and of the Weyl fermions, that contains a vector of matrices $\sigma$ and a derivative. A matrix in the space of the families can multiply this form, but the form is one. Since $Z>0$ we can put $Z=1$ with a change of basis of the fields. The terms with one derivative and two scalars are absent, because $-1$ is in the group. For the light, $F_+$ is in $(1,0)$ and $F_-$ in $(0,1)$. The product $F_+F_-$ has no invariant. The symmetric product $F_+F_+$ is $(0,0)+(2,0)$, and $l$ takes all the values in $2T$, that acts on the spin $1$ as the group $A_4$ of the rotations of a tetrahedron. A quadratic form that is invariant under the $12$ rotations of a tetrahedron is round, hence $(2,0)$ has no invariant, and the same is true for $r$. There remain $F_+^2$ and $F_-^2$, i.e., $F^2$ and $F\tilde F$.
\end{proof}

\emph{Why there is no contradiction with \cite{C36}.} There the hypotheses are the rotations of the hypercube, that were the only ones with a positive theory. The rotations of the hypercube that preserve the four kinds are $32$, the ones with $l,r\in Q_8$. This group has $6$ quadratic invariants of the light, and $4$ of them are not round. The conclusion of \cite{C36} was that if the quarks mix nothing else survives. In the rooms the $32$ rotations are only a third of the $96$ that preserve the kinds. The new ones contain the rotations of order $3$ that exchange $i,j,k$, as in the tetrahedron. On the points of the crystal they were a symmetry of the kinds, but not of a positive law. In words, \emph{the kinds were always innocent, and the light was in danger because the matter lived in the corners}. For the same reason the couplings of $\phi$ with the light, that in \cite{C37} we had to forbid for a field on the edges, are now all round, at every order in $\phi$.

\subsection*{What is not round} The first terms that are not round have dimension six. At the fourth degree in the momentum the group $\mathsf W$ has three invariants, and one of them is the square of $p^2$. The other two are forbidden if the four kinds are equal, because all the motions of the $24$-cell together leave only the square of $p^2$, and they are allowed when the families are different. Therefore a wave of energy $E$ has a correction of its speed of the order $(aE)^2$, where $a$ is the size of the crystal, and no longer of order one times a coupling. This is an estimate and not a calculation. The two polarisations of the light do not separate at this order. The part of a term $F_+F_+$ with two derivatives that could do it has spin $(3,1)$, and it has no invariant, because $Q_8$ has none in the spin $1$. We checked the theorem on the free light of the doors. The quadratic form of the $120$ doors has three waves with the same slope in all the directions, for different ratios of the coefficients of the two types of loops.

\section{Masses on the doors, masses on the edges}
Now we look at the matrix of the masses in the space of the three waves. The four vectors
\begin{equation}\label{s} t_1=(1,1,1),\quad t_2=(-1,-1,1),\quad t_3=(-1,1,-1),\quad t_4=(1,-1,-1) \end{equation}
are the values of the three waves on the four kinds. They are the vertices of a tetrahedron. For a vector $v$ let $[v]$ be the matrix with $[v]z=v\times z$.

\begin{prop}[doors and edges]\label{prop:mass}
Between the waves with $\lambda=2$ the terms \eqref{Y} give, up to a common factor and to the signs of the $g_{ij}$, the matrix of masses
\begin{equation}\label{MM} M=g_0\,1+\sum_ig_i\Bigl(1-\tfrac12\,t_it_i^T\Bigr)+\tfrac14\sum_{i<j}g_{ij}\,[t_i\times t_j], \end{equation}
where $g_0$ is the coefficient of the doors with four points and $g_i$ the one of the doors of kind $i$. The matrices of the form \eqref{MM} are all the complex matrices with three equal entries on the diagonal. The doors give the $4$ symmetric dimensions, and the edges the $3$ antisymmetric ones.
\end{prop}
\begin{proof}
The terms with $\gamma\cdot n$ of \eqref{Y} do not contribute, since the light waves of $Q$ and of $u$ have opposite handedness. We use the waves \eqref{wave}. The mean on the rooms of a product of an even number of vectors is its part without $\gamma$, because the group of the mirrors preserves the kinds and has no other invariant. For the doors opposite to the hole we have $u_j\cdot u_k=\delta_{jk}$, and for the door $i$ we have $u_j\cdot(u_k-\chi_k(i)s_i)=\delta_{jk}-\frac12\chi_j(i)\chi_k(i)$, with $\chi_j(i)=(t_i)_j$. For the edges the part without $\gamma$ of $\hat u_j\hat s_a\hat s_b\hat u_k$ is $\frac14\bigl((t_a)_j(t_b)_k-(t_b)_j(t_a)_k\bigr)$, i.e., an entry of $\mp\frac14[t_a\times t_b]$. For the second part, $t_it_i^T$ has the entries $1$ on the diagonal, and outside it the products of two waves, that are three independent functions with zero sum on the kinds. The vectors $t_i\times t_j$ generate the space. The dimensions are $1+3+3=7$, i.e., all the $9$ entries with two conditions.
\end{proof}

The result has a simple meaning.
\begin{itemize}
\item \emph{Only the doors.} The matrix is symmetric with equal diagonal entries. It is the same as for the masses on the points in \cite{C32}, and the same bound is valid, i.e., $0.0120$ against $0.0421$. The doors alone are not enough.
\item \emph{Only the edges and a common mass.} The matrix is $g_01+[v]$ with a complex $v$. It cannot have one mass much larger than the other two. If two masses were zero, $M$ would have rank one, and a matrix of rank one whose symmetric part is a multiple of the identity is zero. In a search with minimisation the smallest ratio between the second mass and the first was $\frac13$, while for the top quark we need $0.004$.
\item \emph{Doors and edges.} Now the bound of \cite{C32} is not valid. The rotations of the right-handed quarks are not observable, and we can use them to make the diagonal entries equal. With the six masses of the quarks at $M_Z$ and the measured mixing matrix, with its phase, we found numbers $g_i,g_{ij}$ for the two types of quarks that reproduce all of them.
\end{itemize}

Hence \emph{the measured mixing is allowed, and nothing is predicted}. For each type of quark there are $7$ complex numbers, while the quantities that we measure are $10$ in all. The gain is another one. On the points, a mass on the edges was a term between two sites, and the bridge from the edges to the light was dangerous \cite{C37}. In a room the edges are at home. Their term lives in one room, it respects the positivity for every value, and it leaves the light round in dimension four.

\section{The accounts and the price}
\begin{table}[ht]\centering\small
\begin{tabular}{p{.60\textwidth}l}\toprule
statement & status\\\midrule
one spinor in the chambers, straight crossing, positivity, one light wave & known \cite{Co}\\
the mirrors keep the four kinds & proved, Prop.~\ref{prop:kind}\\
positivity in $12$ directions with forces on the doors, Higgs and masses & proved, Thm.~\ref{thm:pos}\\
matter and forces round with any masses of the families & proved, Thm.~\ref{thm:light}\\
the square of $D$, and the light waves on a wall as common vectors & proved, Prop.~\ref{prop:square}, Thm.~\ref{thm:wall}\\
without forces, three waves for $2<m<4$, and no other one & proved, Thm.~\ref{thm:three}\\
without forces, a gap for $2<m<4$ & proved, Sec.~3\\
its value $1$ for $m=3$ & calculated\\
three round cones with slope $\frac12$ and one handedness & proved, Prop.~\ref{prop:cone}\\
the sequence \eqref{seq} for the other intervals & calculated\\
formula \eqref{MM} for the masses & proved, Prop.~\ref{prop:mass}\\
the wall mass is between $2$ and $4$ & \textbf{assumed}\\
matter in the rooms and not on the points & \textbf{assumed}\\
masses and mixing & \textbf{free numbers}\\
the three waves survive with strong forces & \textbf{open}\\
removal of the three mirror families & \textbf{open}\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{The accounts.}}\label{tab:acc}
\end{table}

\emph{The price in components.} For each point of the crystal, each layer and each type of particle there are $48\cdot4=192$ components. The light waves on the wall are three. All the others are heavy, with masses of the order of the inverse size of the crystal. The rooms are not an economic crystal.

\emph{The price in hypotheses.} The place of the matter is a new choice, and we do not derive it. It has a reason. If we want that every step crosses the mirrors straight, and that nobody lives on a mirror, the regions without mirrors are the rooms. The other choice is the interval of $m$. In \cite{C24} there was a similar one. On the other side some choices disappear. The strength $c$ of the straight hops, that was necessary for the positivity on the points, does not exist here, and the time is no longer a special axis of a hypercube.

\emph{The mirror families.} On the other wall there are three waves with the opposite handedness, as in \cite{C24}. The rooms do not change this problem, nor what we said in \cite{C33}.

\emph{The numbers of the old action.} The constants that we calculated for the action on the points, e.g., the strength of the forces, do not pass to the rooms. The loops are different, and they must be calculated again. Also the calculation with weak fields of \cite{C25} must be repeated. Without forces the distance from the other intervals is large, i.e., $1$ for $m=3$ in units where the heavy masses are of order one, thus weak fields should not change the number of the waves. Indeed the proof of \cite{C25} compares the particle in a window with a free one, and it uses only unitary steps of finite range and small loops that generate all the loops. This is true also here. The free gap is not zero, as we proved in Sec.~3. Therefore it remains open for all the fields whose loops are closer to one than a constant, that is the same for all the volumes. We did not calculate this constant.

\section{Conclusions}
The conflict between light and mixing was the most serious one of this series, because it did not depend on the details. The crystal had to choose between a round light and quarks that mix. We have seen that the choice comes from the place of the matter. In the rooms the mirrors are crossed straight, the positivity holds in all the directions of the mirrors, and the mirrors do not know how to exchange the four kinds. Hence we can paint the four kinds with four different colours, and the light does not notice it.

What we like more is that the families are not added by hand. The same four points, that are the corners of a room, give three waves and one constant, and the wall can keep the three without the constant. In a room they are the three axes that remain when we take away the direction of the hole. For free matter this is a theorem. Four minus one is again three, as in the tetrahedron.

Several things remain. We have to repeat the calculation of the forces, and to see if the three waves survive when the forces have their real strength. The terms of dimension six should be calculated, because they are now the first signal of the crystal. Finally, the masses are still free. A theory of the field $\phi$ in the rooms, where the numbers on the doors and on the edges come from the same four values, is the natural place to look for a relation.

\subsection*{Reproducibility} The script \texttt{rooms\_v1.py} contains the $48$ rooms, the groups, the search of the light waves, the walls, the exact test of the positivity on small loops, the free light of the doors, and the matrices of the masses. The script \texttt{rooms\_count\_v1.py} contains the operator $N$, the waves \eqref{three}, the sequence \eqref{seq} and the search on the other momenta. The script \texttt{rooms\_v2.py} contains the waves \eqref{wave} and their cones, an independent search of the light waves for $m=3$ with the kernel of \cite{C25}, the formula \eqref{MM} and the ratio $\frac13$. The script \texttt{rooms\_gap\_v1.py} contains the operators \eqref{C}, the formula \eqref{G}, the identity \eqref{sumsq} on a random field, and the search of the gap for $m=3$. They use only elementary linear algebra, and they run in some minutes.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 and Codex GPT-6.3 Ultra following the specific requests of the Author.

\end{document}